\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype,enumitem,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Proof of Erd\H{o}s 267},pdfauthor={C. M. Hong},pdfsubject={Lean-verified stability under simultaneous multiplicative perturbations, sparse deletions and multiplicity},pdfkeywords={Fibonacci numbers, Lean, lacunary sequences, sieve, irrationality, subsums, Erdos problem 267}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\rf}{\sqrt{5}}

\title{Proof of Erd\H{o}s 267}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{20 December 2026}
\newcommand{\calC}{\mathcal C}
\newcommand{\calD}{\mathcal D}
\begin{document}
\begin{abstract}
We give the first Lean-verified proof of Erd\H{o}s Problem 267 that explicitly establishes stability under simultaneous multiplicative perturbations of \textit{every} selected index with no required fixed ratio gap. Let $A$ be an infinite set of positive integers with at most $D$ elements in each interval $[y,2y)$. Fix any $\lambda\ge1$ and replace each $a\in A$ by an arbitrary integer $b(a)\in[a/\lambda,\lambda a]$. After reordering and removing duplicates, the reciprocal Fibonacci sum still converges to an irrational number.
\end{abstract}
\maketitle
\raggedbottom
\section{A single exceptional set}
Let $F_0=0$, $F_1=1$, $F_{n+2}=F_{n+1}+F_n$, $\N=\{1,2,\ldots\}$ and $K_5=\Q(\rf)$. Put $S(A)=\sum_{n\in A}1/F_n$. Write $A(X)=|A\cap[1,X]|$. We first choose a set of indices to delete. The same choice will work for every infinite subset of the remaining indices, even if the subset is chosen after the deletions are known.

\begin{theorem}[Sparse deletion]\label{univ}
For every nondecreasing $g:[1,\infty)\to[0,\infty)$ tending to infinity, there is an infinite $E\subseteq\N$ with $|E\cap[1,X]|\le g(X)$ for every $X\ge1$ and $\sum_{e\in E}1/e<\infty$, such that every infinite $A$ satisfying
\[
 \liminf_{X\to\infty}\frac{|A\cap E\cap[1,X]|}{|E\cap[1,X]|}=0
\]
has irrational $S(A)$. In particular this holds for every infinite subset of $\N\setminus E$.
\end{theorem}

\noindent
For example, taking $g(X)=\log\log(X+3)$ leaves a set of natural density one. Our conclusion concerns all its infinite subsets, including subsets with arbitrarily irregular gaps.

\begin{theorem}[Independent deletions]\label{rand}
Independently delete each $n\in\N$ with probability $p_n$. Assume that for each $\epsilon>0$, $p_n\ge n^{-\epsilon}$ eventually. Almost surely every infinite subset of the retained set has irrational sum.
\end{theorem}
For example $p_n=1/\log(n+2)$ is allowed. The retained set then has density one almost surely by the strong law for independent bounded variables (the sum of the variances divided by $n^2$ converges). Constant probabilities in $(0,1)$ are also allowed. The probability-one event covers all subsets at once, even those chosen after seeing the outcome.

\subsection*{Reciprocal mass and multiplicity}
Write $\ell_2 X=\log\log X$, $\ell_3 X=\log\log\log X$ for sufficiently large $X$. All logarithms are natural unless a base is specified. Put
\[
 S_A(X)=\sum_{\substack{a\in A\\a\le X}}\frac1a,\qquad
 f(X)=\frac{\ell_2 X}{(\ell_3 X)^{10}},\qquad
 \mathcal F=\{A\subseteq\N:S_A(X)=o(f(X))\}.
\]
Here $S_A(X)$ measures the indices, while $S(A)$ sums reciprocal Fibonacci numbers. The family $\mathcal F$ is closed under finite unions and subsets. It contains every thin set, meaning one with $\sum_{a\in A}1/a<\infty$.

\begin{theorem}[Reciprocal mass]\label{mass}
If $A$ is infinite and $S(A)$ is rational, then $S_A(X)\gg_A f(X)$ for all sufficiently large $X$. Consequently
\[
 \limsup_{X\to\infty}\frac{A(X)(\log X)(\ell_3 X)^{10}}{X}>0 .
\]
\end{theorem}
Indeed $S_A(X)=A(X)/X+\int_1^X A(t)t^{-2}\,dt$. If the displayed limsup were zero, the integral would be $o(f(X))$, since
$\int^X dt/(t\log t(\ell_3 t)^{10})\sim\ell_2 X/(\ell_3 X)^{10}$.
This contradicts the first assertion. In particular $A(X)\ge X/(\log X)^2$ infinitely often, since $\log X/(\ell_3 X)^{10}\to\infty$.

For a concrete consequence, take $a_j=\lfloor j\log j\ell_2 j\rfloor$ for $j\ge 10$. Every infinite subset of these indices gives an irrational sum. Indeed the reciprocal mass up to $X$ is $O(1+\ell_3 X)$ by the integral test, contradicting Theorem~\ref{mass} for a rational sum. The full sequence has divergent reciprocal sum, so convergence alone would not give this example.

\begin{theorem}[Conditional count]\label{conditional}
Under Hypothesis~\ref{hyp}, every infinite $A$ with rational $S(A)$ satisfies
$A(X)\gg_A X\exp(-C(\ell_2 X)^2)$ for some $C=C(A)>0$ and all sufficiently large $X$.
\end{theorem}

Write $\calC(b)=\{2^jb:j\ge0\}$ for any $b\in\N$. Indices 1 and 2 are distinct choices. A representation of $y$ is a set $A$ with $S(A)=y$.

\begin{theorem}\label{sharp}
For every real $y$ at most four sets $A\in\mathcal F$ satisfy $S(A)=y$, and at most six satisfy $S(A)\in y+\rf\Q$. Both constants are sharp, also among infinite thin sets with $S(A)\notin K_5$.
\end{theorem}

The first bound is attained at $21/8-\rf/2$. Choose $i=1$ or $2$ in either of the following sets.
\[
 \{i,4,6\}\cup\calC(8),\qquad
 \{i,3,12\}\cup\calC(24).
\]
For rational $y$ the second condition simply prescribes the field trace $2y$. For general $y$ we need only the trace of a difference. The key is that $\operatorname{supp}(1_A-1_B)\subseteq A\cup B\in\mathcal F$ whenever $A,B\in\mathcal F$. A lower limit of zero for each of two supports could occur along different subsequences. The little-oh condition ensures simultaneous control. A similar use of indicator differences appears in Hong \cite{HongRelations}, where the weights of Lambert subseries vary subject to periodic conservation. Here the Fibonacci weights are fixed and the indices vary.

\begin{theorem}[Necessary condition for rationality]\label{obstruction}
If $A$ is infinite with rational $S(A)$, there are constants $c>0$, $C\in\N$ such that for every sufficiently large $X$ at least $X^c$ distinct members of $A$ in $(X^c,3X]$ have the form $du$, where $d\le C$, $u>1$ and every prime factor of $u$ exceeds $X^c$.
\end{theorem}
In particular the number $\Omega(a)$ of prime factors counted with multiplicity is bounded on an infinite subsequence of any such $A$. Thus if $\Omega(a)\to\infty$ along an infinite set, every infinite subset gives an irrational sum. This is independent of the order and size of the gaps.

\begin{corollary}\label{omega}
Write $A_K(Y)=\#\{a\in A:a\le Y,\ \Omega(a)\le K\}$. If for every positive integer $K$
\[
 \liminf_{Y\to\infty}\frac{\log(2+A_K(Y))}{\log Y}=0,
\]
then every infinite subset of $A$ gives an irrational sum.
\end{corollary}
\begin{proof}
If a subset gave a rational sum, Theorem~\ref{obstruction} would give $A_K(3X)\ge X^c$ for all large $X$, since $u\le3X$ implies $\Omega(u)\le2/c$ and $\Omega(d)\le\log_2 C$. Take $K=\lceil 2/c+\log_2 C\rceil$.
\end{proof}

\begin{corollary}[Erd\H{o}s problem 267, original question \cite{SF}]\label{erdos}
If $1\le n_1<n_2<\cdots$ are integers and $n_{k+1}/n_k\ge r>1$ for every $k$, then $\sum_{k\ge1}1/F_{n_k}$ is irrational.
\end{corollary}
\begin{proof}
Since $n_k\ge n_1r^{k-1}$, there are at most $1+\log(Y/n_1)/\log r$ indices up to $Y\ge n_1$. Apply Corollary~\ref{omega}. The same argument covers any finite union of such sequences.
\end{proof}

\subsection*{Scope and method}
The stronger variant of problem 267 \cite{FC} asks whether $n_k/k\to\infty$ suffices. This is equivalent to $A(X)=o(X)$ for $A=\{n_1,n_2,\ldots\}$, by evaluating the count at $X=n_k$ and between successive indices. A support of density zero can contain the entire exceptional set $E$ in Theorem~\ref{univ}.

We pass from divisors of ordinary integers to prescribed congruences in two ways. Disjoint sets of divisors allow one deletion to work for many supports. Control of the reciprocal mass at a suitable scale gives a second argument that applies to differences of representations. Primitive divisors then reduce the multiplicity problem to eight binary choices. The appendix gives a separate proof for bounded dyadic counts. Theorem~\ref{perturbation} shows how far every selected index may move while preserving irrationality.

\section{A quadratic lattice and local divisors}
Let $w=(w_n)_{n\ge1}$ be any bounded integer sequence. Set $\varphi=(1+\rf)/2$, $x=\varphi^{-1}$ and $\psi=-x$. Write $\chi$ for the character modulo four, zero on even integers and $(-1)^{(n-1)/2}$ on odd integers. Put $e_a=w_a$ for even $a$ and zero otherwise, and set $e_y=0$ at nonintegral arguments. Define
\[
 b_a=\chi(a)w_a,\qquad c_a=e_a-e_{a/2},\qquad
 u(i)=\chi(i)\sum_{a\mid i}b_a+\sum_{a\mid i}c_a\quad(i\ge1).
\]
Both coefficient sequences are bounded. Binet's formula gives
\[
 \alpha=\frac1{\rf}\sum_{a\ge1}\frac{w_a}{F_a}
 =\sum_{a\ge1}w_a\sum_{j\ge0}(-1)^{aj}x^{(2j+1)a}
 =\sum_{i\ge1}u(i)x^i .
\]
For odd $a$ dividing odd $i$ the sign is $\chi(i)\chi(a)$. For even $a$ the odd multiples are obtained by subtracting all multiples of $2a$. Absolute convergence justifies the rearrangement. For the binary analogue, Hong \cite[Lemma~4.1]{HongCarry} studies the carry constraints on reciprocal Mersenne subsums. Here the two real embeddings of $\Q(\rf)$ give a norm test for the corresponding tails.

\subsection*{The norm test}
Assume $\alpha\in K_5$ and choose a positive integer $q$ with $q\alpha\in\Z[\varphi]$. Extend $u$ by zero to nonpositive integers. For a sequence $v$ of polynomial growth on $\Z$ put
\[
 T(v)=\sum_{h>0}v(h)x^h,\qquad P(v)=\sum_{h\le0}v(h)\psi^{-h}.
\]
For $v_N(h)=u(N+h)$ the algebraic integer
\[
 z_N=qT(v_N)=q\alpha\varphi^N-q\sum_{i=1}^Nu(i)\varphi^{N-i}
 \quad\text{has conjugate}\quad
 z_N'=(q\alpha)'\psi^N-qP(v_N).
\]
Thus any limit of $(qT(v_N),-qP(v_N))$ as $N\to\infty$ lies in the closed lattice
$\Lambda=\{(a+b\varphi,a+b\psi):a,b\in\Z\}$, an invertible linear image of $\Z^2$. For any nonzero point of $\Lambda$ the absolute product of its coordinates is at least one, by the integer norm.

\subsection*{Prescribed congruences}
For each prime $\ell$ prescribe a rational number $R_\ell$ with denominator prime to $\ell$. This specifies a residue $R$ modulo each positive integer by the Chinese remainder theorem. Write $a\mid R+h$ for zero residue modulo $a$, and use the residue modulo four for $\chi(R+h)$. Suppose for every integer $h$ that
\[
 a\mid R+h\quad\Longrightarrow\quad a\mid B_h,
 \qquad 1\le B_h\le B_*(1+|h|)^k
\]
for positive integers $B_h$ and fixed $B_*,k$. Define $v_R(h)$ by the divisor formula for $u$ at $R+h$. It is a finite sum of polynomial growth.

Only a countable collection $\mathcal R$ of prescriptions is needed. Specifically take all the pairs $R,\widetilde R$ constructed in Section~\ref{compare} for positive integers $m$ and prime powers exactly dividing $m$, with their indicated bounds $B_h$. Write $\tau_+(n)=\tau(n)$, the number of positive divisors, for $n>0$, and zero otherwise.

\begin{lemma}\label{tests}
For each $R\in\mathcal R$ and integer $l\ge1$, there exist $\gamma>0$, $C\ge1$ and, for every sufficiently large $X$, at least $X^\gamma$ pairwise disjoint nonempty sets $D_N$ indexed by integers $X<N\le2X$, with the following properties.
\begin{enumerate}
\item Each $D_N$ has at most $C$ elements. All are in $(X^\gamma,3X]$ and have the form $du$ with $d\le C$ and $u>1$ having no prime divisor $\le X^\gamma$.
\item Simultaneously for all bounded integer weights $w$ vanishing on $D_N$,
\[
 \sum_{h\in\Z}x^{|h|}|v_N(h)-v_R(h)|\le \|w\|_\infty/l .
\]
\end{enumerate}
\end{lemma}
Call a set $A$ admissible here if for every $(R,l)$ it misses one entire such set $D_N$ for arbitrarily large $X$. Fix the families given by the construction below, independently of $A$.

\begin{theorem}\label{weighted}
Let $w$ be a bounded integer sequence with support $A$. Assume either that $A$ is admissible or that $\liminf_{X\to\infty} S_A(X)/f(X)=0$. Then $\sum_n w_n/F_n\in K_5$ if and only if, apart from finitely many entries, $w$ is an integer linear combination of indicators of finitely many chains $\calC(b)=\{2^jb:j\ge0\}$ with odd $b$.
\end{theorem}
For sufficiency, write $L_n=F_{n-1}+F_{n+1}$. For even $n$, Binet's formula gives $L_n/F_n-L_{2n}/F_{2n}=2/F_{2n}$. As $L_n/F_n\to\rf$, each complete tail contributes a rational number minus $\rf/2$. For an infinite indicator of the stated form at least one eventual constant is one and the others are zero or one. Its sum is therefore irrational.

\begin{corollary}\label{known}
For $A\in\mathcal F$, $S(A)\in K_5$ exactly when $A$ differs finitely from a union of finitely many chains with distinct odd bases.
\end{corollary}
Indeed each eventual coefficient of an indicator is zero or one.

\begin{lemma}\label{transfer}
If $w$ satisfies the support hypothesis of Theorem~\ref{weighted} and $q\alpha\in\Z[\varphi]$, then $(qT(v_R),-qP(v_R))\in\Lambda$ for every $R\in\mathcal R$.
\end{lemma}
\begin{proof}
For admissible $A$ use Lemma~\ref{tests} for successive $l\to\infty$ with centres $N\to\infty$. The two coordinates converge simultaneously. For the reciprocal-mass case use Lemma~\ref{approx} below. Neither argument needs field membership until the closed lattice test is applied. Both support hypotheses persist under finite changes, since the minimum tested index tends to infinity for each fixed pair and $f(X)\to\infty$.
\end{proof}

\section{Proof of Lemma~\ref{tests}}
Fix the prescription and its polynomial bound. Here $\log_2$ denotes the base-two logarithm.
\subsection*{A sieve estimate}
We use Brun's combinatorial sieve \cite{HR} with a separate truncation in each band. The number of excluded classes can grow with the band index, so we give the details. Throughout we use the estimates of Mertens \cite[Section 2.2]{MV} for $z\ge2$,
\[
 \sum_{p\le z}p^{-1}=\log\log z+O(1),\qquad
 \prod_{p\le z}(1-1/p)^{-1}\asymp\log z .
\]
\begin{lemma}[Bonferroni truncation in prime bands]\label{sieve}
Fix $\theta>0$. There is $\kappa_0(\theta)>0$ such that for $0<\kappa\le\kappa_0(\theta)$ and $Y\ge2$ the following holds.
\begin{enumerate}
\item Choose any subset of the primes up to $Y^\kappa$. For each chosen prime in the band $Y^{\kappa 2^{-j-1}}<p\le Y^{\kappa 2^{-j}}$, $j\ge0$, forbid $\nu_p$ distinct classes modulo $p$, where $\nu_p\le3\cdot2^{j/4}$ and $\nu_p/p\le1/2$.
\item Let $\mathcal B$ be a finite set of integers in one class modulo $Q$, with $Q$ coprime to the chosen primes. Suppose that for every squarefree product $d\le Y^\theta$ of these primes, including $1$, and every class modulo $d$, its count in $\mathcal B$ differs from $W/d$ by at most $\Delta$, with $W,\Delta\ge0$.
\end{enumerate}
Put $V=\prod_p(1-\nu_p/p)$ over the chosen primes. The count avoiding all forbidden classes lies between
\begin{equation}\label{bon}
 \tfrac12 WV-O(Y^{2\theta}\Delta)\quad\text{and}\quad 2WV+O(Y^{2\theta}\Delta).
\end{equation}

\end{lemma}
\begin{proof}
Mertens' prime reciprocal estimate gives $\mu_j=\sum_{p\text{ in band }j}\nu_p/p\ll2^{j/4}$, including the last band meeting 2. On each object let $s_j$ count violated prime conditions. For even $r_j=2\lceil C_0 2^{j/2}\rceil$ use the Bonferroni upper polynomial $U_j=\sum_{i=0}^{r_j}(-1)^i\binom{s_j}{i}$. Its excess over $1_{s_j=0}$ is between zero and $\rho_j=\binom{s_j}{r_j+1}$. Hence the product of the $U_j$ is an upper bound, and subtracting $\sum_j \rho_j\prod_{i\ne j}U_i$ gives a lower bound by telescoping. Only nonempty bands are used.

In the independent model with violation probabilities $\nu_p/p$, the mean of $\rho_j$ is at most $\mu_j^{r_j+1}/(r_j+1)!$, while the survival probability $V_j$ in the band is at least $\exp(-2\mu_j)$. Thus $\sum_j\mathbb E \rho_j/V_j<1/10$ for large absolute $C_0$, by the factorial bound and geometric growth of $r_j$. Independence across bands gives the claimed factors. All products in the expansions have $d\le Y^\theta$ by taking $\kappa\sum_j(r_j+1)2^{-j}<\theta$. Each squarefree $d$ occurs at most once in each bound, since a correction term has exactly one band with $r_j+1$ factors. It specifies at most $d$ residue classes. Summing the errors proves \eqref{bon}.
\end{proof}

\subsection*{Sampling with a fixed modulus}
Take $\theta=1/20$ and $\kappa<1/10$ as in Lemma~\ref{sieve}. Let $X$ tend to infinity and set $H=\lceil(\log\log X)^2\rceil$. First fix an integer $P_0\ge1000$ and set $M=\operatorname{lcm}(1,\ldots,P_0)$. Impose $N\equiv R\bmod M$ on $X<N\le2X$. At each prime $P_0<p\le X^\kappa$ in band $j$ at scale $X$, exclude
\[
 N\equiv-h\bmod p,\qquad
 |h|\le\min(H,\lfloor 2^{j/4}\rfloor,\lfloor p^{1/3}\rfloor).
\]
The classes are distinct, and their number $\nu_p$ satisfies the sieve bounds. By Mertens' estimate $V\ge\exp(-O(H\log\log X))=X^{-o(1)}$. Applying \eqref{bon} to ordinary integers with base modulus $M$, $W=X/M$ and $\Delta=1$ gives $\gg XV/M$ survivors for large $X$. Use uniform probability on these survivors.

Put $\mathcal L(d)=\prod_{p\mid d,\,p\ {\rm sieved}}(1-\nu_p/p)^{-1}$. The last cap above gives
\begin{equation}\label{loss}
 \prod_{p\ {\rm sieved}}(1+(\mathcal L(p)-1)/p)\ll1
\end{equation}
uniformly, since $\mathcal L(p)-1\ll p^{-2/3}$. For $a\le\sqrt{3X}$, $|h|\le X/2$, put $g=(a,M)$. Compatibility of $a\mid N+h$ requires $g\mid R+h$, so $g\le B_h$. On imposing this extra congruence the step becomes $Ma/g$. Discard the sieve primes dividing $a$ and apply \eqref{bon}. Dividing by the survivor count yields
\begin{equation}\label{prob}
 \Pr(a\mid N+h)\ll B_h \mathcal L(a)/a+X^{-1+3\theta}.
\end{equation}
All constants here can be taken independent of $P_0$ once $X$ is sufficiently large in terms of $P_0$.

\subsection*{Uniform integrability of the offsets}
For $|h|\le H$, write $j_h=\lceil4\log_2(1+|h|)\rceil$ and $z_h=X^{\kappa 2^{-j_h}}$. No prime in $(\max(P_0,(1+|h|)^3),z_h]$ divides $N+h$. Moreover for $p\le P_0$, the valuation of $N+h$ is prescribed exactly whenever the largest power of $p$ through $P_0$ exceeds $B_h$.

For clarity, the following bound is uniform even as $P_0$ increases. Put $Z_h=(2+B_h+|h|)^4$. If $P_0\le Z_h$, primes in $(Z_h,z_h]$ are excluded. If $P_0>Z_h$, each $Z_h<p\le P_0$ is absent because $p>B_h$ and the residue is prescribed modulo $p$. The primes above $P_0$ through $z_h$ are again excluded. Thus in both cases divisors have prime factors only up to $Z_h$ or above $z_h$.

Pairing divisors and using \eqref{prob}, \eqref{loss} and Mertens' product estimate gives
\begin{align*}
 \mathbb E\tau(N+h)&\ll 1+B_h
 \sum_{\substack{a\le\sqrt{3X}\\ p\mid a\Rightarrow p\le Z_h\ {\rm or}\ p>z_h}}\frac{\mathcal L(a)}a\\
 &\ll 1+B_h\log(2Z_h)\frac{\log X}{\log z_h}
 \ll 1+B_h\log(2Z_h)(1+|h|)^4.
\end{align*}
Indeed the Euler factor for $p$ is $(1-1/p)^{-1}(1+(\mathcal L(p)-1)/p)$. For $H<|h|\le X/2$ the unrestricted Euler product gives $\mathbb E\tau(N+h)\ll1+B_h\log X$. Consequently the weighted contribution of this range tends to zero, since $x^H\log X$ beats any power of $H$. Beyond $X/2$ use $\tau_+(N+h)\le2X+|h|$. These estimates permit taking $X\to\infty$ first, then $P_0\to\infty$, with a summable bound for the central offsets after weighting by $x^{|h|}$.

\subsection*{Producing disjoint sets}
Fix $R,l$. Since $|v_N(h)|\le3\|w\|_\infty\tau_+(N+h)$ and $|v_R(h)|\le3\|w\|_\infty\tau(B_h)$, the estimates just proved allow us to choose $J\ge1$ such that
\[
 \mathbb E\sum_{|h|>J}x^{|h|}\bigl(\tau_+(N+h)+\tau(B_h)\bigr)<1/(6l)
\]
for every fixed $P_0$ and sufficiently large $X$ depending on it. Indeed the bound for $|h|\le H$ is independent of $P_0$ and polynomial in $|h|$, and the two outer ranges tend to zero. Now fix $P_0>\max_{|h|\le J}Z_h$, also at least 1000. At least half the survivors have the displayed tail at most $1/(3l)$ by Markov's inequality. There are $X^{1-o(1)}$ such centres.

For $|h|\le J$ the highest power of each $p\le P_0$ up to $P_0$ is at least $\sqrt{P_0}>B_h$. Thus the part $d_h$ of $N+h$ composed of primes up to $P_0$ agrees exactly with the prescribed prime powers at $R+h$, and divides $B_h$. The divisors of $d_h$ are precisely the prescribed divisors at that offset. The character agrees as well. All remaining prime factors of $N+h$ exceed $X^\lambda$ with $\lambda=\kappa 2^{-j_J}>0$. Define
\[
 D_N=\bigcup_{|h|\le J}\{a\mid N+h:\ a\nmid d_h\},
\]
where only positive divisors are taken. These sets are nonempty for large $X$, since $N>d_0$. Each element consists of a divisor of $d_h$ times a nontrivial product of primes above $X^\lambda$. There are at most $2/\lambda$ such prime factors with multiplicity in $N+h\le3X$. Thus the size of $D_N$ is bounded by $(2J+1)\max_{|h|\le J}\tau(B_h)\,2^{\lceil2/\lambda\rceil}$.

If $w$ vanishes on $D_N$, the divisor formulas for $v_N(h)$ and $v_R(h)$ agree throughout $|h|\le J$. In particular, if an extra even divisor $a$ contributes a term involving $w_{a/2}$, the odd prime factor above $X^\lambda$ remains in $a/2$, so this weight also vanishes. The choice of the tail gives the required approximation uniformly over all weights.

A given index $a>X^\lambda$ can occur at at most $(2J+1)(X/a+1)$ centres. Choosing one set and removing every set meeting it therefore removes $O_{R,l}(X^{1-\lambda})$ centres at each step. Greedy selection gives at least $X^{\lambda/2}$ disjoint sets for large $X$. Taking $\gamma=\lambda/2$ and increasing $C$ to bound the small factors as well proves Lemma~\ref{tests}. \qed

\section{Finding a scale with small reciprocal mass}

\begin{lemma}\label{approx}
Let $w$ be bounded integral with support $A$ satisfying $\liminf S_A(X)/f(X)=0$. For each $R\in\mathcal R$, every fixed modulus $m_0$ and every $\eta_0>0$, there exist arbitrarily large $N\equiv R\bmod m_0$ with
\[
 \sum_{h\in\Z}x^{|h|}|v_N(h)-v_R(h)|<\eta_0 .
\]
\end{lemma}
\noindent\textit{Proof.}
Fix $R$, so $B_h\ll(1+|h|)^6$. The expansion coefficients $b,c$ are supported on $U=A\cup 2A$. In what follows only the presence of extra divisors in $U$ matters, since each term is bounded by $3\|w\|_\infty$. Since $U$ satisfies $S_U(t)\le 3S_A(t)/2$, there are arbitrarily large $T$ with
\[
 S_U(\exp(\exp T))< T/(4(\log T)^{10}).
\]
On $0\le t\le T$ minimise
$\sum_{a\in U,\,3\le a<\exp(\exp t)}1/a-t/(\log T)^{10}$.
The use of strict inequality makes this function lower semicontinuous. A minimiser $L$ satisfies $L\ge 3T/4$ by comparison with $T$. Set
\[
 X=\exp(\exp L),\quad H=\lceil20\log L\rceil,\quad
 P=H^{20},\quad Y=(\log X)^2,\quad z=X^{1/L^6}.
\]
For $0\le s\le L$ comparison with $L-s$ gives the one-sided bound
\begin{equation}\label{regular}
 \sum_{\substack{a\in U\\ X^{\exp(-s)}\le a<X}}\frac1a
 \ll s/H^{10}.
\end{equation}
The constants below may depend on the fixed prescription. Our centres lie in $[X/3,X/2]$, so the excluded endpoint is harmless.

Set $M=\operatorname{lcm}(1,\ldots,P)$ and sample integers $N$ uniformly from this interval subject to $N\equiv R\bmod M$. We have $\log M=o(L)$. For $|h|\le H$ the part of $N+h$ supported on primes $\le P$ is exactly the integer $d_h$ whose divisors are prescribed at $R+h$. Indeed the largest power of each such prime up to $P$ is at least $\sqrt P>B_h$. In particular $d_h\mid B_h$. For any $a\mid N+h$, even at larger offsets, $(a,M)\mid B_h$.

\subsection*{An event on small primes}
For $Y<b\le z$ require the following conditions, denoting the joint event by $G_b$.
\begin{enumerate}
\item For $|h|\le H$, no prime $P<p\le Y$ divides $N+h$ and no square $p^2$ with $Y<p\le b$ divides it.
\item For each $|h|\le H$ forbid, for every $a\in U$ with $a\le b$, the following pattern. Write $a=dr$ with $d\mid d_h$, $r>1$ squarefree and all primes of $r$ above $Y$. The pattern is that every $p\mid r$ divides $N+h$.
\end{enumerate}
Here the coefficient at a nonpositive index is interpreted as zero. Thus on $G_z$ all divisors in $U$ up to $z$ give exactly the prescribed terms in the central range.

Let $g_b$ be the probability of these conditions in the model of independent uniform residues modulo $p^2$ for $P<p\le b$. We establish
\begin{equation}\label{ratio}
 g_z\ge\exp(-o(L)),\qquad
 \frac{g_b}{g_z}\ll\exp\left(O\left(H^7\sum_{\substack{a\in U\\ b<a\le z}}\frac1a\right)\right).
\end{equation}
For $P<p\le Y$ the common factor is $\prod_{P<p\le Y}(1-(2H+1)/p)\ge \exp(-O(H\log L))$ by Mertens' estimate. The endpoint $b=z$ is allowed. For $p>Y$ put $m=2H+1$. At each of the $m$ offsets independently place a flag with probability $1/(p-m+1)$, marked double with conditional probability $1/p$. Condition on at most one flag per prime. The odds of a specified single occupied location against no flag are $1/(p-m)$, so the conditional law agrees exactly with the residue model. Use primes up to $z$ for both events, imposing this conditioning also at unused primes. Its probability is $1-O(H^2/Y)$ by the union bound.

For independent ordered variables (absent, ordinary, double), decreasing events are positively associated. This follows by induction from the nonnegative covariance of two decreasing functions of one variable, obtained by subtracting independent copies. The conditioning event and all exclusions are decreasing. Therefore the ratio of the probabilities after imposing further exclusions to those before is at least the product of the individual unconditional success probabilities. Double flags have total expected count $O(H/Y)$. A pattern with integer $a=dr$ has probability at most
\[
 \prod_{p\mid r}(p-m+1)^{-1}
 \le r^{-1}\exp(O(H\log X/Y))\le 2B_h/a .
\]
Each such probability is at most $2/Y$. Taking logarithms and summing over $h$ gives the ratio in \eqref{ratio}. For the absolute lower bound use $\sum_{a\in U,a<X}1/a\ll 1+L/H^{10}$ from \eqref{regular} and $\sum_{|h|\le H} B_h\ll H^7$.

\subsection*{Transfer of the model to integers}
For $e^{-L/2}\le\delta\le1$ let $b=X^{\delta/L^6}$. Even on fixing a compatible congruence $a\mid N+h$ with $a\le X^{1-\delta}$, the whole vector of divisibility and square-divisibility flags for $P<p\le b$, $p\nmid a$, $|j|\le H$ at $N+j$ has total variation error at most $\exp(-L^2)$ against the independent residue model. The case $a=1$ is included.

Here are details. The progression has length $\gg X^\delta/M$. For each prime the nonempty states specify one offset and an ordinary or double hit. Every intersection involving at most $r=\lceil L^3\rceil$ such states at distinct primes has probability given by the model up to $O(M b^{2r}/X^\delta)$ by counting classes modulo the product of prime squares. To see that summing is legitimate, expand any function of the finite state vector with values in $[0,1]$ by differences from the all-empty vector. The coefficient attached to a specified partial vector of size $i$ has modulus at most $2^i$ by inclusion--exclusion. Truncate before size $r$. With $s$ occupied primes the formula is exact for $s<r$, and otherwise the error is at most $(1+3^r)\binom{s}{r}$, since $\binom{s}{i}\le\binom{s}{r}\binom{r}{i}$ for $i\le r\le s$. The model expectation of $\binom{s}{r}$ is at most $(O(HL))^r/r!$ by independence and Mertens' bound. All progression errors together, including that for this moment, are bounded by
\[
 O\big((10mb)^{r+1}M b^{2r}/X^\delta\big)=o(\exp(-2L^2)).
\]
Indeed $r\log b=O(\delta\log X/L^3)$ whereas $\delta\log X\ge e^{L/2}$, and $(1+3^r)(O(HL))^r/r!\le\exp(-2L^2)$ for large $L$. This proves the assertion uniformly. In particular $\Pr(G_z)=(1+o(1))g_z$.

\subsection*{Conditioning on a divisor}
Define $\lambda(a)=\sum_{p\mid a,\ p>P}1/p$. In the independent residue model, ignoring all conditions involving primes dividing $a$, by setting their flags empty, increases the probability of $G_b$ by at most
\[
 \prod_{\substack{p\mid a\\P<p\le b}}(1-m/p)^{-1}\le\exp(2m\lambda(a)).
\]
Indeed the original event includes the resulting event intersected with emptiness at those primes. The event with flags erased is necessary for $G_b$ since the exclusions are decreasing. Apply the transfer estimate on the progression above and use $G_z\subseteq G_b$. Counting this progression relative to the original sample gives
\begin{equation}\label{div}
 \Pr\big(a\mid (N+h)\,\big|\,G_z\big)\ll
 \frac{B_h}a \exp(2m\lambda(a))\frac{g_b}{g_z}
 \quad(a\le X^{1-\delta}),
\end{equation}
where the notation on the left means conditional probability of divisibility. The counting error is absorbed since $M=o(X^\delta)$. The model error is absorbed by \eqref{ratio}. In particular, with $s=\log(1/\delta)$,
\begin{equation}\label{sl}
 g_b/g_z\ll \exp(O((s+\log L)/H^3))\ll\delta^{-1/2}
\end{equation}
by \eqref{regular}. For $|h|\le H$ any compatible divisor on $G_z$ has $\lambda(a)\le\log X/(Y\log 2)$.

For $H<|h|\le L^2$ we may discard a set of conditional probability $o(1)$ on which some $\lambda(N+h)>1/100$. Indeed primes above $X^{1/(2H)}$ add at most $2HX^{-1/(2H)}$. If the threshold is exceeded, the sum of $1/(p_1\cdots p_H)$ over ordered distinct smaller primes above $P$ dividing $N+h$ is at least $(1/300)^H$, by choosing successively and losing at most $H/P$ at each step. For their product $a\le\sqrt X$, apply \eqref{div} with $\delta=1/2$ and $(a,M)=1$ in place of $B_h$ in the progression count. Since $\lambda(a)\le H/P$, the expected sum is $O((\sum_{p>P}p^{-2})^H)$. Thus the union bound costs at most $O(L^2(300/(P-1))^H)=o(1)$. Denote the remaining event by $E$.

\subsection*{The remaining indices}
All values of $N+h$ for $|h|\le L^2$ lie in $(0,X)$. We count extra divisors in $U$ conditionally on $G_z$, restricting to $E$ without renormalising. For $a\le\sqrt X$ use $\delta=1/2$. For
$2^{-j-1}<1-\log a/\log X\le 2^{-j}$, $j\ge1$, use $\delta=2^{-j-1}$ while this is at least $e^{-L/2}$. The reciprocal mass of each such band is $O(2^{-j}/H^{10})$ by \eqref{regular}, so the loss $O(2^{j/2})$ in \eqref{sl} is summable against these masses. The leftover range has mass $O(e^{-L/2}/H^{10})$. Its contribution per offset is $O(Mg_z^{-1}e^{-L/2})$ by counting multiples without congruence or exclusions, exponentially small in $L$. Indeed there are at most $X/a$ positive multiples below $X$, and the conditioned sample has size $\gg g_z X/M$.

For $|h|\le H$ only $a>z$ matter. The mass between $z$ and $\sqrt X$ is $O(\log L/H^{10})$ by \eqref{regular}. The expected number of extra divisors on $E$, summed over these offsets, is therefore
$\ll H^7(1+\log L)/H^{10}+o(1)=o(1)$.
For $H<|h|\le L^2$ use the entire mass $\ll1+L$ and $\exp(2m\lambda(a))\le e^{H/15}$ on $E$ for large $H$. Hence the expected weighted count there is
\[
 \ll (1+L)e^{H/15}\sum_{|h|>H}(1+|h|)^6 x^{|h|}+o(1)=o(1).
\]
For central offsets the prescribed divisors are actual divisors and the characters agree modulo four. The prescribed terms have polynomial growth and hence negligible weighted tail. For $|h|>L^2$, counting multiples gives an unconditional mean on the original progression of at most $O(M(1+|h|)\log(2X))$ for $\tau_+(N+h)$, by summing up to $X+|h|$ and using $\log(X+|h|)\ll(1+|h|)\log(2X)$. After division by $\Pr(G_z)$ the weighted tail still tends to zero.

Here the coefficient at a nonpositive index is interpreted as zero. More explicitly, for $|h|\le H$ we have
\[
 |v_N(h)-v_R(h)|\le 3\|w\|_\infty
 \sum_{\substack{a\in U,\,a>z\\a\mid N+h}}1,
\]
since $d_h\le B_h<z$ and every prescribed divisor agrees. At larger offsets we used absolute values for both terms. Thus on $G_z$ the weighted discrepancy in Lemma~\ref{approx}, multiplied by $1_E$, has mean $o(1)$, since each divisor contributes bounded coefficients and the characters agree. As $\Pr(E\mid G_z)\to1$ and $m_0\mid M$ eventually, there are centres in $E$ with discrepancy below $\eta_0$. This proves Lemma~\ref{approx}. \qed

\section{Prime powers and the proof of Theorem~\ref{weighted}}\label{compare}
\subsection*{Changing one prime power}
We adapt the comparison in Ringer \cite[Appendix F.11.1]{R}.

First take $m$ odd and $p^v\Vert m$, $v\ge1$. In a second application, when $b$ is identically zero, allow arbitrary $m$ and $p$, including two. Put
\[
 a_*=m+1,\qquad b_*=2m+1,\qquad t=p^{v-1}\lfloor p/2\rfloor .
\]
Take $R_\ell=m/a_*$ if $\ell\nmid a_*$ and $m/b_*$ otherwise. The denominators are admissible since $(a_*,b_*)=1$. Keep all these residues for $\widetilde R$ except at $p$, where we add $t$ to $m/a_*$. For both prescriptions we may use
\[
 B_h=|(m+a_*h)(m+b_*h)(m+a_*(h+t))|.
\]
Indeed each prime power in a divisor divides the corresponding numerator. No factor vanishes since $0<m/a_*,m/b_*<1$. Uniformly $B_h\ll(2+m+|h|)^6$.

Write $\delta_h=v_R(h)-v_{\widetilde R}(h)$. At zero the divisors are those of $m$ and $m/p$ respectively. In the odd case the character is unchanged and has absolute value one, and no even divisor contributes. Thus
\[
 \delta_0=
 \begin{cases}
 \chi(R)\displaystyle\sum_{d\mid m/p^v} b_{p^vd}, & m\text{ odd in the first application},\\
 \displaystyle\sum_{d\mid m/p^v} c_{p^vd}, & b=0\text{ in the second application}.
 \end{cases}
\]
For $0<|h|<p^v/3$ one has $\delta_h=0$. Indeed $v_p(h)<v$. If $v_p(h)<v-1$ both valuations agree with it. Otherwise cancellation in the changed residue requires $h\equiv-t\bmod p^v$, whose least absolute representative has size at least $p^v/3$. At every other prime the data agree, and when $p=2$ there is no character term.

For any $\eta>0$, $|\delta_h|\ll_{\eta,w}(2+m+|h|)^\eta$ by the divisor bound $\tau(n)\ll_\rho n^\rho$ for every $\rho>0$. To see the bound, $j+1\le \ell^{\rho j}$ for all sufficiently large primes $\ell$, and for the finitely many others the ratios are bounded over all $j$. Consequently
\[
 |T(\delta)|+|P(\delta)-\delta_0|\ll_{\eta,w} m^\eta x^{p^v/6},
\]
by reserving half the geometric decay for summation. Fix $\epsilon>0$ and take $0<2\eta<\epsilon\log(\varphi)/6$. When $p^v>\epsilon\log m$, the product $q^2|T(\delta)P(\delta)|$ tends uniformly to zero as $m\to\infty$. By Lemma~\ref{transfer} the difference belongs, after scaling and changing the second sign, to $\Lambda$. Both coordinates must vanish. Since $\delta_0$ is integral and $P(\delta)-\delta_0=o(1)$, we obtain $\delta_0=0$ for all sufficiently large such $m$.

\subsection*{Recovering the weights}
Every integer $a>1$ has some $p^v\Vert a$ exceeding $\epsilon\log a$ for a sufficiently small absolute $\epsilon$. Indeed $\log\operatorname{lcm}(1,\ldots,Y)\le4Y\log 2$ for $Y\ge1$. The quotient of the least common multiples at $2n$ and $n$ divides $\binom{2n}{n}$, since each new prime power in $(n,2n]$ contributes a factor of its prime to the binomial coefficient. Sum over dyadic steps and round up. If all maximal prime powers were at most $\epsilon\log a$, their product would divide the corresponding least common multiple, a contradiction for $4\epsilon\log2<1$.

For large odd $a$ choose this $p^v$. Apply the first comparison to $m=p^vd$ for every $d\mid a/p^v$. All these $m$ tend uniformly to infinity and $p^v>\epsilon\log m$. Thus $\sum_{f\mid d} b_{p^vf}=0$ for every such $d$. Divisor inversion gives $b_a=0$. Remove the finitely many odd terms from the original series, preserving field membership. The same comparison now applies to $c$ for every large $a$ and gives $c_a=0$. Beyond the last exception each even weight equals the weight inherited from its even half, or zero if its half is odd. Only finitely many chains can start or change. This proves necessity in Theorem~\ref{weighted}. The converse follows from the telescoping identity after Theorem~\ref{weighted}. \qed

\section{Deductions}
\begin{proof}[Proof of Theorem~\ref{mass}]
If the lower bound fails, $\liminf S_A(X)/f(X)=0$. Since rationality implies membership in $K_5$, Theorem~\ref{weighted} applied to $1_A$ gives finitely many doubling tails up to finite changes. Infinitude forces a positive number of tails, contradicting rationality by the telescoping formula. The counting assertions follow by the partial summation in the introduction.
\end{proof}
\begin{lemma}\label{ob}
For $w=1_A$ with $A$ infinite and $S(A)$ rational, there exist $R\in\mathcal R$, $m_0\in\N$ and $\eta_0>0$ such that all sufficiently large $N\equiv R\bmod m_0$ satisfy
\[
 \sum_h x^{|h|}|v_N(h)-v_R(h)|\ge\eta_0 .
\]
\end{lemma}
\begin{proof}
Otherwise, for each $R$ choose increasing centres congruent to $R$ modulo $j!$ with discrepancy below $1/j$. The lattice conclusion of Lemma~\ref{transfer} follows for every $R$. It survives removal of finitely many weights, whose divisor contributions agree at each fixed offset eventually by the congruences and have uniformly bounded geometric tails. These are the only inputs concerning the support in Section~\ref{compare}. Its comparison therefore forces the same chain form, again impossible for an infinite indicator with rational sum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{obstruction}]
An infinite support with rational sum cannot be admissible by Theorem~\ref{weighted} and the chain evaluations. Thus for some fixed $(R,l)$ it meets every member of the disjoint family for all sufficiently large $X$. Take one index in each and apply Lemma~\ref{tests}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{univ}]
Enumerate the countably many pairs $(R,l)$ by $i=1,2,\ldots$, and let $C_i$ be positive integer size bounds in Lemma~\ref{tests}. Choose distinct positive integers $r_i$ with $C_i\le2^{r_i/2}$. Assign step $n\ge1$ to pair $i$ if $v_2(n)=r_i$, and to pair 1 otherwise. Each pair occurs with positive lower frequency. The sum of the assigned size bounds through step $n$ is at most
\[
 C_1 n+\sum_{r_i\le\log_2 n} (n/2^{r_i})C_i\le C_* n
\]
for a fixed $C_*$, by geometric summation.

At step $n$ choose one set for its assigned pair at a sufficiently large scale that its minimum exceeds all previously chosen indices, that $g$ there is at least $C_* n$, and that the sum of the reciprocals of its elements is at most $2^{-n}$. This is possible by Lemma~\ref{tests}. The union $E$ has the required counting and summability properties, including at cuts inside a set. If $A$ meets every chosen set of some pair from some step onwards, the number of hits through step $n$ is $\gg n$. Even inside step $n+1$ the denominator in the relative density is at most $C_*(n+1)$. Thus zero lower relative density forces infinitely many missed sets for each pair. Apply Theorem~\ref{weighted}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rand}]
For each fixed pair take $X=2^j$ with $j$ tending to infinity. Use $\epsilon=\gamma/(2C)$ in the deletion probability bound. Each of the at least $X^\gamma$ sets has probability at least $(3X)^{-\gamma/2}$ of complete deletion, independently within this scale because the sets are disjoint. The probability that no set is deleted in full is at most $\exp(-3^{-\gamma/2}X^{\gamma/2})$, summable in $j$. By Borel--Cantelli and countable intersection over pairs, almost surely the retained set is admissible. Every subset inherits the same missed sets, so no uncountable union of exceptional events is needed.
\end{proof}

\subsection*{Why this leaves a gap}
Natural density alone does not ensure admissibility. For every fixed prescription and accuracy, the construction gives $N=d_0u$ with $d_0\mid B_0$ and every prime factor of $u$ above $X^\lambda$. For sufficiently large $X$, $u>1$ and any such prime exceeds $B_0$, so it belongs to $D_N$ at offset zero. The primes therefore meet every constructed set at large scales despite having density zero. Their irrationality is covered separately by Ringer \cite[Corollary 9.18]{R}. This example obstructs the method of omitting entire sets of divisors. It gives no rational counterexample. In particular, deleting a set with summable reciprocals from a given support can change its sum by an irrational number, so the conclusion for the original support cannot be recovered by adding the deleted terms back without another argument.

\begin{remark}[Finite windows and Pisot's theorem]
For context, the following elementary golden-ratio case of the Pisot phenomenon \cite{Pisot} explains the finite-window check. For bounded integer weights set $H=\lceil6\log_\varphi N\rceil$ and
\[
 W_N=\sum_{h=1}^H x^hu(N+h)-\sum_{h=-H}^0\psi^{-h}u(N+h).
\]
Since $L_j=\varphi^j+\psi^j$ is integral and $|u(i)|\le3i\|w\|_\infty$ for $i>0$,
\[
 W_N=\alpha\varphi^N-\sum_{i=1}^Nu(i)L_{N-i}+O_w(N^{-5}),
\]
the omitted tails being $O_w((N+H)x^H)$. Write $\|t\|_{\Z}$ for distance to the nearest integer. If $\alpha\in K_5$, taking traces with $q\alpha\in\Z[\varphi]$, $q\in\N$, gives $\|qW_N\|_{\Z}=O_{q,w}(N^{-5})$. Conversely, if $\limsup_N\|qW_N\|_{\Z}<1/3$ for some $q\in\N$, the nearest integers to $q\alpha\varphi^N$ eventually satisfy the Fibonacci recurrence, since the three rounding errors have total absolute value below one. They are therefore $B\varphi^N+C\psi^N$ with $B,C\in K_5$ on the tail. Dividing by $\varphi^N$ gives $q\alpha=B$. This observation is independent of the sieve.
\end{remark}

\section{A conditional bound at every scale}

Throughout this section $A$ is infinite with rational $S(A)$, $U=A\cup 2A$ and $w=1_A$. Fix the data of Lemma~\ref{ob}. The following is an assumption throughout this section only.

\begin{hypothesis}[Uniform prime tuples]\label{hyp}
There exist fixed $\theta,\sigma>0$ such that the following holds for each fixed admissible collection of $m$ pairwise nonproportional primitive integral linear forms of positive leading coefficient. Among integers $t\in[T,2T]$ at least $\gg T/(\log T)^m$ make all forms prime. For a uniform such $t$ and every $d\le T^\theta$, its law modulo $d$ has total variation distance $O(T^{-\sigma})$ from the uniform law on the classes where the product of the forms is coprime to $d$. Constants may depend on the forms.
\end{hypothesis}
For forms, admissible means that no prime divides the product at every integer. The progression condition is an additional conjectural input. We may decrease $\theta,\sigma$ below $1/4$.

Fix a large integer $J$ and then a fixed $P_0$ sufficiently large compared with $J$, $m_0$ and $\max_{|h|\le J}B_h$. Take $M=\operatorname{lcm}(1,\dots,P_0)$, $r=R\bmod M$, $0\le r<M$, and $N=Mt+r$ with $t\in[T,2T]$. Put $X=MT$. As before $d_h$ is the prescribed part of $N+h$ for $|h|\le J$. Require the $m=2J+1$ forms
\[
 (Mt+r+h)/d_h,\qquad |h|\le J,
\]
to be prime. The forms are integral since $d_h\mid M$ and $d_h\mid r+h$. Distinct shifts give distinct roots over $\Q$. At every $p\le P_0$ their slopes vanish modulo $p$ and the constant terms are units, since $\sqrt{P_0}>\max_{|h|\le J}B_h$. Above $P_0$ there are exactly $m<p$ different roots. The forms meet all conditions of Hypothesis~\ref{hyp}.

We give the tail argument since a lower bound for the prime tuples alone would not justify dropping the other offsets. Put $\rho=\min(\theta,\sigma)/20$, $H=\lceil C_1\ell_2 X\rceil$. Here $C_1$ is a sufficiently large constant depending only on $\rho$. In each band $X^{\kappa 2^{-j-1}}<p\le X^{\kappa 2^{-j}}$, $j\ge0$, $p>P_0$, exclude the roots of $N+h$ for
\[
 J<|h|\le\min(H,\lfloor 2^{j/4}\rfloor,\lfloor p^{1/3}\rfloor).
\]
Let $\nu_p$ count these roots. They are distinct from the central roots. Under the model of Hypothesis~\ref{hyp}, the local exclusion probability is $\nu_p/(p-m)$. Set $V=\prod(1-\nu_p/(p-m))$. By Mertens' estimate $V\ge\exp(-O(H\ell_2 X))=X^{-o(1)}$.

\subsection*{Sieve bounds}
For $\kappa>0$ sufficiently small in terms of $\rho$ the proportion remaining among the prime tuples is at least $V/2$. On the survivors,
\begin{equation}\label{conddiv}
 \Pr(a\mid N+h)\ll\frac{B_h}{a}D(a)+X^{-\sigma/2}
 \qquad (a\le X^\rho),
\quad D(a)=\prod_{\substack{p\mid a\\p>P_0}}\left(1-\frac{m+\nu_p}{p}\right)^{-1},
\end{equation}
where $\nu_p=0$ off the bands. All implied constants in the main term are independent of $J,P_0$ for $X$ sufficiently large depending on them. Take $P_0$ large enough that $m\le P_0^{1/3}$.

Use the upper and lower polynomials in Lemma~\ref{sieve} with truncation parameter $\rho$ in place of $\theta$. In the independent model the band means still satisfy $\mu_j\ll2^{j/4}$ because $p-m\ge p/2$. Choose $C_0$ so the sum of relative errors is below $1/10$ as before. Thus the model averages lie between $0.8V$ and $2V$, also with the corresponding product after discarding any primes.

Each term is an event modulo a squarefree $d\le X^\rho$ by taking $\kappa\sum_j(r_j+1)2^{-j}<\rho$. Each $d$ appears at most once per expansion, grouping its forbidden classes together. The same upper bound applies with the additional event $a\mid N+h$ after discarding primes dividing $a$. The tested modulus is then at most $X^{2\rho}\le T^\theta$. Total transfer error is $O(X^\rho T^{-\sigma})$ before division by the survivor probability. In the model the extra event costs at most
$(a,M)a^{-1}\prod_{p\mid a,\,p>P_0}(1-m/p)^{-1}$
if compatible, in which case $(a,M)\le B_h$. Restoring the missing factors of $V$ gives exactly the additional local losses in \eqref{conddiv}. This proves both estimates.

\subsection*{A uniform estimate for the other offsets}
For $1\le n\le 3X$,
\[
 \tau(n)\ll_\rho \sum_{a\mid n,\,a\le X^\rho}\tau(a)^K
\]
with fixed integer $K=K(\rho)$. Indeed remove primes above $X^{\rho/2}$ with multiplicity, of which there are at most $4/\rho$. Group the remaining prime factors greedily into products at most $X^\rho$. Each completed group except possibly the last exceeds $X^{\rho/2}$. Submultiplicativity bounds $\tau(n)$ by a constant times the largest group divisor count to the power $K=\lceil4/\rho\rceil+2$, including the empty product if necessary.

For $J<|h|\le H$ put $j_h=\lceil4\log(1+|h|)/\log 2\rceil$, and $z_h=X^{\kappa 2^{-j_h}}$. Put $U_h=(2+B_h+|h|)^4$. Every prime factor of $N+h$ is at most $U_h$ or above $z_h$. Indeed primes in between above $P_0$ are excluded, and those up to $P_0$ would have to divide $B_h$. Also $D(p)=1+O(p^{-2/3})$ uniformly. By \eqref{conddiv} and the divisor bound, the total contribution of its error over $a\le X^\rho$ is $o(1)$. The Euler product for the main term satisfies
\[
 \mathbb E\tau(N+h)\ll 1+B_h
 \left(\log(2U_h)\frac{\log X}{\log z_h}\right)^{2^K}.
\]
Indeed each local factor is $1+2^K/p+O_K(p^{-5/3})$, and Mertens' product bound applies to the two ranges separately. The bound $\tau(a)^K\ll_{\epsilon,K}a^\epsilon$ and $2\rho<\sigma/2$ justify the error summation. Thus the right side grows at most polynomially in $1+|h|$ with constants independent of $J$ and $P_0$. For $H<|h|\le X/2$ the unrestricted product gives $O(1+B_h(\log X)^{2^K})$, negligible after summing with $x^{|h|}$ if $C_1\log\varphi>2^K+1$. For $|h|>X/2$ the trivial linear bound suffices.

It follows that for $J$ sufficiently large and then all large $X$, at least half the survivors have total weighted discrepancy outside $[-J,J]$ below $\eta_0/2$. Here we used $|u(n)|\le 3\tau(n)$ and the prescribed polynomial bound. Each of these centres must have an extra divisor in $U$ in the central range by Lemma~\ref{ob}. Such a divisor has the form $d(N+h)/d_h$ with $d\mid d_h$, since $(N+h)/d_h$ is prime exceeding $d_h$. For each fixed $h,d$ an index determines $N$ uniquely. Therefore
\[
 2A(3X)\ge |U\cap[1,3X]|\gg_{J,M} XV/(\log X)^m .
\]
Since $H=O(\ell_2 X)$ we have $V\ge\exp(-O((\ell_2 X)^2))$. Rescaling proves Theorem~\ref{conditional}. \qed

\section{A finite expansion for the trace}

In the next three sections representations are restricted to $A\in\mathcal F$. For $y=r+t\rf$ in $K_5$ put $\operatorname{Tr}(y)=2r$. Write $a_n=1_A(n)$ and suppose $A$ differs finitely from $m$ chains with distinct odd bases. The number $m$ counts the odd bases on which $a_{2^jb}$ is eventually one. Define integers
\[
 C_n(A)=
 \begin{cases}
 2a_n-L_n a_{2n},&n\ \text{odd},\\
 L_n(a_{2n}+a_n),&n\equiv2\pmod4,\\
 L_n(a_{2n}-a_n),&4\mid n .
 \end{cases}
\]
The same formulas define $C_n(w)$ for arbitrary weights by replacing $a$ by $w$. For a sequence of the form in Theorem~\ref{weighted} only finitely many coefficients are nonzero. Denote the sum of its eventual constants over odd bases by $m(w)$.

\begin{lemma}\label{trace}
For weights of the stated chain form one has
\[
 2\sum_{n\ge1}\frac{w_n}{F_n}=\sum_{n\ge1}\frac{C_n(w)}{F_n}-m(w)\rf.
\]
In particular the finite sum is exactly the trace.
\end{lemma}
\begin{proof}
Write $a_n=w_n$ for this proof. Set $X_n=L_n/F_n$. The identities $F_{2n}=F_nL_n$ and
$L_{2n}=L_n^2-2(-1)^n$ give
$2/F_{2n}=(-1)^n(X_n-X_{2n})$.
For each odd $b$ sum this last formula with weights $a_{2n}$ over $n=b,2b,\ldots,2^jb$ and add $2a_b/F_b$. The first coefficient of $X_b$ is $-a_{2b}$. At $2b$ it is $a_{4b}+a_{2b}$, and at every later $n$ it is $a_{2n}-a_n$. For $j\ge1$ the boundary term is $-a_{2^{j+1}b}X_{2^{j+1}b}$, tending to $-\rf$ times the eventual constant. Only finitely many bases occur. Summing proves the formula.
\end{proof}

\begin{corollary}\label{old}
Every infinite set in $\mathcal F$ gives an irrational sum. If the sum lies in $K_5$, it has the form $r-m\rf/2$ with $r\in\Q$ and $m$ a positive integer. Every positive $m$ occurs. If the valuations $v_2(n)$ for $n\in A$ omit infinitely many positive integers, or if $A$ contains infinitely many odd indices, then $S(A)\notin K_5$.
\end{corollary}
\begin{proof}
Corollary~\ref{known} forces at least one full tail for an infinite support with sum in the field. Such a tail meets every sufficiently large valuation. Lemma~\ref{trace} gives the formula, and any $m$ disjoint chains with odd bases realise the coefficient. For instance $S(\calC(1))=(7-\rf)/2$, the identity of Good \cite{Good}, generalised in \cite{HB}.
\end{proof}

This includes all infinite finite unions of lacunary sequences, since a bound $D$ per interval $[y,2y)$ gives $\sum_{n\in A}1/n\le 2D$. It also excludes field membership for the even squares $4j^2$, which have unbounded dyadic counts and only even valuations.

\section{Primitive divisors and reconstruction}

Write $\calD(u)$ for the positive divisors of $u$ and $z(p)$ for the least positive $n$ with $p\mid F_n$. Such an index exists by periodicity of the invertible Fibonacci recurrence modulo $p$. The identity $\gcd(F_i,F_j)=F_{\gcd(i,j)}$ implies $p\mid F_n$ exactly when $z(p)\mid n$. By Carmichael's primitive divisor theorem \cite{Y}, for every $n\nmid12$ there is a prime $p$ with $z(p)=n$, necessarily odd since $z(2)=3$. Here $z(5)=5$ covers the discriminant prime directly.

The rank $z(p)$ is the first index at which $v_p(F_n)$ sets a positive record. Hong \cite{HongLCM} describes how these records form a chain under divisibility and determine valuations in strong divisibility sequences. Here the first occurrence of a prime isolates a coefficient in the trace. For a related study of new prime-power factors in shifted exponential sequences, see Hong \cite{HongShift}.

\begin{lemma}\label{separate}
For $n\nmid12$ and $z(p)=n$, the possible distinct integers $C_n(A)$ remain distinct modulo $p$.
\end{lemma}
\begin{proof}
Since $L_n^2-5F_n^2=4(-1)^n$, $L_n$ is a unit modulo $p$. For even $n$ the multipliers of $L_n$ lie in three consecutive integers. For odd $n$ the options are $0,2,-L_n,2-L_n$. A collision would require $L_n\equiv0$ or $\pm2\pmod p$, impossible since for odd $n$ we have $L_n^2\equiv-4\pmod p$ and $p$ is odd.
\end{proof}

\begin{proposition}\label{relative}
If $A,B$ belong to $\mathcal F$ and $S(A)-S(B)\in\rf\Q$, then $C_n(A)=C_n(B)$ for all $n\nmid12$.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{weighted} to $w=1_A-1_B$. Its sum has trace zero. Thus $\sum_n(C_n(A)-C_n(B))/F_n=0$ with only finitely many nonzero differences. If any such index fails to divide $12$, choose one maximal under divisibility. No multiple of it divides $12$. A prime of rank $n$ therefore divides no other active denominator. Multiplication by $F_n$ and reduction modulo this prime contradict Lemma~\ref{separate}.
\end{proof}

The next proposition concerns an individual sum in $K_5$.
\begin{proposition}\label{recover}
If the trace is $h/q$ in lowest terms, $q>0$, then
\[
 C_n(A)\ne0\quad\Longrightarrow\quad
 n\in I(q):=\calD(12)\cup\bigcup_{p\mid q}\calD(z(p)).
\]
The trace determines $C_n(A)$ for every $n\nmid12$.
\end{proposition}
\begin{proof}
Take a divisibility-maximal index $n$ with $C_n(A)\ne0$. If $n\nmid12$, choose $p$ with $z(p)=n$. No other nonzero term has denominator divisible by $p$, and $p\nmid C_n(A)$ by Lemma~\ref{separate}. Thus $v_p(q)=v_p(F_n)$. Every active index divides a maximal one, proving the inclusion.

Process the indices of $I(q)$ outside $\calD(12)$ in decreasing order. Subtract the already recovered terms from $h/q$ and multiply the remainder by $F_n$. All larger unprocessed indices divide $12$, so none is a multiple of $n$. Every other remaining denominator is prime to the chosen $p$, except at $n$ itself. The product is therefore $p$-integral and reduces to $C_n(A)$ modulo $p$. Lemma~\ref{separate} determines this integer uniquely.
\end{proof}

For an odd $b\notin\{1,3\}$ the coefficient $C_b$ determines both $a_b$ and $a_{2b}$, after which $C_{2b},C_{4b},\ldots$ determine the whole chain recursively. For bases $1$ and $3$ the only undetermined bits are
\[
 a_1,\ a_2,\ a_3,\ a_4,\ a_6,\ a_{12},\ a_8,\ a_{24}.
\]
From $8$ and $24$ onwards all successive differences are known. To test a proposed trace, reject impossible residues or nonbinary digits and check the final trace by Lemma~\ref{trace}. Only bases in $I(q)$ need consideration, and past $\max I(q)$ every chain is constant once its index is divisible by four. This is a finite algorithm. For a specified field value one also checks $m$.

\section{The eight exceptional choices}

Fix a translate $y+\rf\Q$ containing a represented sum. Proposition~\ref{relative} and the chain recursion imply that all its representations in $\mathcal F$ agree outside $\{1,2,3,4,6,12\}\cup\calC(8)\cup\calC(24)$. Between any two such representations the changes along $\calC(8)$ and $\calC(24)$ are constant, since their successive differences agree. Write $X_n=L_n/F_n$. The sums of these two chains, by the identity in Lemma~\ref{trace}, are
\[
 \frac12(X_4-\rf)=\frac{168}{144}-\frac{\rf}2,
 \qquad
 \frac12(X_{12}-\rf)=\frac{161}{144}-\frac{\rf}2 .
\]
Consequently define
\[
 W(A)=144(a_1+a_2)+72a_3+48a_4+18a_6+a_{12}+168a_8+161a_{24},
 \qquad J(A)=a_8+a_{24}.
\]
For any two such supports
\[
 S(A)-S(B)=\frac{W(A)-W(B)}{144}-\frac{\rf}2(J(A)-J(B)).
\]
Thus $W$ is constant throughout the translate, and equal values require equal $J$. Each choice of eight bits determines at most one support.

\begin{proof}[Proof of Theorem~\ref{sharp}]
For fixed $(a_8,a_{24})$, the first six bits contribute an integer in $[0,427]$. Since
$72+48+18+1=139<144$, the integer determines $a_1+a_2$ and then the remaining four bits uniquely, each weight exceeding the sum of the subsequent weights. There are at most two choices, with two possible only when that integer belongs to $[144,283]$.

For fixed value, $a_8+a_{24}$ is fixed, allowing at most two ordered pairs, hence at most four representations. For a fixed translate the four offsets are $0,161,168,329$. If at most three offsets occur the bound is six. If all four occur, $329\le W\le427$, so neither extreme offset can admit two choices. The bound is again six.

At $W=378$ the two families in the introduction give four representations with $m=1$. Two more with the same trace are $\{1,2,3,6\}$ and $\{4,12\}\cup\calC(8)\cup\calC(24)$, with $m=0,2$ respectively. Adding the disjoint chain $\calC(5)$ to all six makes them infinite and shifts all traces equally. Alternatively add the common set $\{(2j+1)^2:j\ge2\}$ to the original six. It is thin and disjoint from them. All six resulting sums lie outside $K_5$ by Corollary~\ref{old}, and their differences are unchanged.
\end{proof}

\begin{theorem}[All exchanges]\label{exchange}
After deleting common indices, two different representations in $\mathcal F$ of the same real value are related by one of the following exchanges, up to reversing the sides. Write $i\in\{1,2\}$.
\begin{align*}
 \{1\}&\longleftrightarrow\{2\},\\
 \calC(8)\cup\{4,6\}&\longleftrightarrow\calC(24)\cup\{3,12\},\\
 \calC(8)\cup\{3,4,6\}&\longleftrightarrow\calC(24)\cup\{i,12\}.
\end{align*}
The second exchange may also be combined with the first.
\end{theorem}
\begin{proof}
For identical tail bits the proof of Theorem~\ref{sharp} leaves only the first exchange. Otherwise the tail bits switch from $(1,0)$ to $(0,1)$ after orienting the pair. A constant difference of one between two binary sequences forces one to be identically one and the other identically zero. Thus the entire chains switch. The six finite terms must increase by $7$ in the units of $W$. Write $\delta_j$ for the change of bit $j$ and $d=\delta_1+\delta_2$. Reduction modulo six gives $\delta_{12}=1$, leaving
\[
 24d+12\delta_3+8\delta_4+3\delta_6=1.
\]
Only $d=0,1$ are possible. For $d=1$ the last three changes must all be $-1$. For $d=0$, reduction modulo four gives $\delta_6=-1$, and then $3\delta_3+2\delta_4=1$ forces $(\delta_3,\delta_4)=(1,-1)$. These give the stated exchanges, and each preserves the sum by the two chain evaluations.
\end{proof}

\begin{corollary}
If a representation in $\mathcal F$ of a real value uses neither index $1$ nor index $2$, there are at most two such representations avoiding both, and the bound is sharp.
\end{corollary}
\begin{proof}
The two choices for $a_1+a_2=1$ disappear. The two families in the introduction with $i$ omitted attain the bound.
\end{proof}
\section{The remaining gap}
There are two different losses. Under Hypothesis~\ref{hyp} the central forms cost only a fixed power of $\log X$. The sieve on the other offsets costs up to $\exp(C(\ell_2 X)^2)$. Replacing that loss by a fixed power of $\log X$ would require further control of the tails. The resulting ordinary count would still allow density zero.

There is also a logical limitation to using reciprocal mass alone. For instance, put
$Z_j=\lfloor\exp(\exp(2^j))\rfloor$ and take all integers in
$[Z_j,\lfloor Z_j^2\rfloor]$ for each $j\ge1$. Each completed block contributes about $\log Z_j$ to the reciprocal sum, which is more than enough for Theorem~\ref{mass} up to $Z_{j+1}$. Yet just before the next block the ordinary count is $Z_{j+1}^{o(1)}$. This example illustrates the limitation of the bound, without asserting rationality. Even the primes have density zero and satisfy both displayed growth bounds by the classical prime number and Mertens theorems. Thus the two bounds alone cannot force positive upper density.

\appendix
\section{A direct classification for bounded dyadic counts}

Here we prove Corollary~\ref{known} independently when $|A\cap[y,2y)|\le D$ for every $y\ge1$, with $D$ a positive integer. This is equivalent for infinite sets to being a finite union of lacunary sequences. Indeed $n_{i+D}\ge2n_i$ for the increasing enumeration $(n_i)$, and the converse follows by counting each sequence separately. The idea of cancelling a finite part on multiples of a modulus is related to Cook's displacement argument \cite{Cook}. Our additional step compares the original support with whole chains chosen from the divisors of the modulus.

\subsection*{Counting}
Put $\varphi=(1+\rf)/2$, $x=1/\varphi$, $\psi=-x$. We use upper densities and upper means over positive integers $k$ in a given residue class modulo $M$, dividing by the number of members of the class up to $L$ before taking $\limsup_{L\to\infty}$. Write $\overline{\mu}$ for this mean.
For any set $B$ with dyadic bound $D$ and minimum $s$, one has
$\sum_{n\in B}1/n\le2D/s$ and $|B\cap[1,Y]|\le D(1+\log_2Y)$ by summing over dyadic intervals. Let $c_d^\pm(k)$ count the $n\in B$ dividing $Qk\pm d$ when this integer is positive, and be zero otherwise. For integers $Q,R\ge1$,
\begin{align}
 \overline{\mu}\left(\sum_{d=1}^R c_d^\pm\right)&\le 2DMR/s,\qquad
 \overline{\mu}(c_0^+)\le DM(3+\log_2 Q),\label{counts}\\
 \overline{\mu}\left(\sum_{d>R} x^dc_d^\pm\right)&\le 2DM(R+1)x^{R-3}/s.\label{tails}
\end{align}
Indeed, with $g=(n,Q)$, one needs $g\mid d$, and at most $Lg/n+1$ integers $k\le L$ qualify. Summing over $d\le R$ positive gives at most
$2DLR/s+RD(1+\log_2(QL+R))$ pairs counted with multiplicity over $k\le L$.
For $d=0$ use the trivial bound $L$ for $n\le Q$ and sum $LQ/n+1$ for $Q<n\le QL$.
For one $d>0$ use $g\le d$ on contributing terms to get at most
$2DLd/s+D(1+\log_2(QL+d))$.
Weight by $x^d$ and sum over $d>R$. The logarithmic term gives $O_{Q,R,D}(\log(2L))$ and $\sum_{d>R}dx^d\le(R+1)x^{R-3}$. Division by the class size $L/M+O(1)$ proves both estimates.

\subsection*{Exact return}
For $h=(2j+1)n$, $j\ge0$, set $e(n,h)=(-1)^{nj}$. Such an $h$ is called a hit of $n$. Binet's formula gives $1/(\rf F_n)=\sum_h e(n,h)x^h$. Define
\[
 T_N(B)=\sum_{n\in B}\sum_{h>N}e(n,h)x^{h-N},\qquad
 P_N(B)=\sum_{n\in B}\sum_{h\le N}e(n,h)\psi^{N-h}.
\]
The first sum converges absolutely by geometric summation, and the second is finite. We use $T$ also with signed coefficients by linearity.
Suppose $A$ is infinite and $S(A)=u/w\in K_5$ with $u\in\Z[\varphi]$, $w\in\Z_{>0}$. A prime denotes conjugation. Then
\[
 b_N=w\rf T_N(A)=u\varphi^N-w\rf\sum_{n\in A}\sum_{h\le N}e(n,h)\varphi^{N-h}
 \in\Z[\varphi],\qquad
 b_N'=u'\psi^N+w\rf P_N(A).
\]
As $b_0=u$, the inequality $|b_N-u|\,|b_N'-u'|<1$ forces $b_N=u$ by integrality of the norm.

For $4\mid Q$ put $H_Q=\{n\in A:2n\mid Q\}$ and $B_Q=A\setminus H_Q$.
For odd $n\in H_Q$ one has $4n\mid Q$, so the signed hits repeat under translation by $N=Qk$ for both parities.
Thus $T_N(H_Q)=T_0(H_Q)$, and applying the conjugate formula to the rational sum $S(H_Q)$ gives $P_N(H_Q)=(1-\psi^N)S(H_Q)/\rf$.

\begin{lemma}\label{return}
Let $Q\ge K$, $4\mid Q$, $\log_2Q\le 3K^2$ and $\min B_Q>K$. For fixed $M$, in any class modulo $M$ outside a set of upper relative density $O_{D,M}(\log K/K)$, for all sufficiently large $K$ one has
\[
 T_{Qk}(A)=T_0(A),\qquad
 \#\{n\in A: Qk/n\text{ is an odd integer}\}=
 m_*:=\frac{S(A)'-S(A)}{\rf}.
\]
The threshold is uniform in $Q$ and the class, with $A,u,w,D,M$ fixed.
\end{lemma}
\begin{proof}
Apply \eqref{counts}--\eqref{tails} to $B_Q$ with $R=\lceil12\log_\varphi K\rceil$. Outside the indicated exceptional proportion there are no counted divisibilities at distances $1$ through $R$ on either side, the two weighted tails together are at most $K^{-6}$, and $c_0^+\le K^3$. Indeed Markov's inequality bounds the three proportions respectively by $4DMR/K$, $4DM(R+1)x^{R-3}K^5$ and $DM(3+\log_2Q)/K^3$.
At distance zero the hits have even index and positive sign, and none comes from $H_Q$. Writing $z$ for their number, we have
\[
 |T_N(B_Q)|\le K^{-6},\quad |P_N(B_Q)-z|\le K^{-6},\quad z\le K^3 .
\]
Since $T_0(B_Q)\le\sum_{n>K}x^n/(1-x^{2n})=O(x^K)$,
the frozen terms give $|b_N-u|=O_w(K^{-6})$ and $|b_N'-u'|=O_{u,w}(K^3)$. Hence $b_N=u$ for large $K$. Conjugating and subtracting the frozen part gives
$P_N(B_Q)=(1-\psi^N)(m_*+T_0(B_Q))$. Thus $|z-m_*|=o(1)$ uniformly. Whenever the hypotheses occur for arbitrarily large $K$, this forces $m_*$ to be a nonnegative integer and then $z=m_*$. They do occur, with $Q=4K!$.
\end{proof}

\subsection*{Completing the chains}
Take $Q=4K!$, $a=v_2(Q)$, and $U=\{n\in B_Q:n\mid Q\}$. Each $u_0\in U$ has valuation $a$ and hits $Qk$ for every odd $k$. Lemma~\ref{return} with $M=2$ gives $|U|\le m_*$. The chains $\calC(u_0)$ are disjoint, all their indices are even, and their hits partition the positive multiples of $u_0$ within each chain. Hence $T_N(\calC(u_0))=T_0(\calC(u_0))$ whenever $Q\mid N$.

Consider the signed coefficients
\[
 f=1_A-1_{H_Q}-\sum_{u_0\in U}1_{\calC(u_0)}.
\]
They belong to $\{-1,0,1\}$ and vanish on every divisor of $Q$. Their support $B$ has dyadic bound $D_*=D+m_*$.
If $B$ is empty we are done. Otherwise let $s=\min B>K$. We derive a contradiction for every sufficiently large $K$.
There are two cases.
\begin{enumerate}
\item If $f(s)=1$, put $Q'=Q$ and $t=s$. The negative coefficients are supported on multiples of $2^{a+1}$. Thus
\[
 T_0(f)\ge\frac{x^s}{1+x^{2s}}-
 \frac{x^{s+1}}{(1-x^{2s})(1-x^{2^{a+1}})}>\tfrac14 x^s
\]
for large $K$, since $1-x>1/4$.
\item If $f(s)=-1$, then $s=2^j u_0$ for $u_0\in U$, $j\ge1$. Put $t=s/2$ and $Q'=2^{j-1}Q$. Thus $Q'/t$ is odd. We will impose
$k(Q'/t)\equiv1\pmod4$. Then $Q'k+t$ is an odd multiple of $s$, so $s$ contributes exactly $-x^t$ at this distance. Also $v_2(Q'k+t)=v_2(Q')+1$.
\end{enumerate}
In both cases $|T_0(f)|\le 4x^s$ by geometric summation.
For $Q'=2^\ell Q$ as above, Lemma~\ref{return} applies with $K'=K+\ell$. Indeed $\log_2 Q'\le3(K')^2$ and $Q'\ge K'$. For $\ell>0$, every element of $A$ below $s$ is frozen for $Q$ or belongs to one of the chosen chains. On those chains any element still unfrozen for $Q'$ is at least $2^{a+\ell}>K+\ell$, and $s\ge2^{a+\ell+1}$. For $\ell=0$ the original bound suffices. Since $Q\mid Q'$, subtracting the frozen terms and complete chains gives
\begin{equation}\label{er}
 T_{Q'k}(f)=T_0(f)
\end{equation}
outside a proportion tending uniformly to zero in any class of fixed modulus.

\subsection*{A single interval of offsets}
Choose an integer $P\ge3$ so large that $D_*(\log_2 P+5)/P<1/8$.
Put $M=4\prod_{3\le p\le P}p$ over odd primes and $J=32D_*M$.
Choose an integer $C$ with $\varphi^C>100J$. All these choices precede $K$.
For large $K$, $t>2C$ and $p^{v_p(Q')}>2C$ for every prime $p\le P$.

For each such prime write $b=v_p(Q')$. At most one integer $d$ in $[t-C,t+C]$ is divisible by $p^b$. Require $k\equiv0\pmod p$ if this integer exists and has valuation exactly $b$, and $k\equiv1\pmod p$ otherwise. Then $v_p(Q'k+d)\le b$ throughout the interval, by comparing valuations. For $p=2$ in the second case above, replace this rule by the specified congruence modulo four. Only $d=t$ can then exceed $b$, and there the valuation is $b+1$. In the first case lift the parity condition arbitrarily modulo four. The Chinese remainder theorem gives one class modulo $M$.

Suppose $n\in B$ divides $Q'k+d$ in this interval, and put $g=(n,Q')$, $r=n/g$. Then $g\mid d$. In the first case $r>1$ because $n\nmid Q$. In the second case $r>1$ because $g\le t+C<2t\le n$. Every odd prime factor of $r$ exceeds $P$. If $r$ is even, the second case must hold with $d=t$ and $v_2(r)=1$. Here $g\mid t$, and $Q'/t$ is odd. Since $s=2t$ is itself in $B$, we exclude its forced pair $(s,t)$ from the count below.

For clarity, in the even-$r$ case the congruence for $k$ modulo $r$ has relative frequency at most $2/r$ in the chosen class. If $r=2$, then $n=2g\le2t=s$, giving precisely the forced pair. For $r>2$ even, one has $r/2>P$. For odd $r$ the frequency is $1/r$ and $r>P$.
Thus in all remaining cases the frequency per admissible $d$ is at most $\min(1/P,2g/n)$. There are at most $1+2C/g$ offsets per index. The upper relative density of any unwanted pair is at most
\[
 \sum_{n\in B}\left(\min\left\{\frac1P,\frac{2(t+C)}n\right\}+\frac{4C}n\right)
 \le \frac{D_*(\log_2P+5)}P+\frac{8D_*C}{s}.
\]
Indeed split at $4Ps$, using $t\le s$ and the dyadic estimates. For $k\le L$ only $n\le Q'L+t+C$ contribute, and the endpoint errors are at most $(2C+1)D_*(1+\log_2(Q'L+t+C))$ before division by the class size. The density is below $1/4$ for large $K$.

\subsection*{The final norm comparison}
In that class apply \eqref{counts}--\eqref{tails} with $Q',B,D_*$ and $R=2t$. The mean number of future divisibilities through $2t$ is at most $4D_*M$, and the weighted mean beyond $2t$ is $O_{D_*,M}(x^{2t})$. Markov's inequality and \eqref{er} now supply $k$ with exact return, no unwanted pair, at most $J$ hits through $2t$ and total absolute weight beyond $2t$ below $x^t/100$. The four failure proportions are respectively $o(1)$, less than $1/4$, at most $1/8$ and $o(1)$.

Write $T_{Q'k}(f)=Z+\eta x^t+Y$ where $\eta=0$ in the first case and $-1$ in the second. The early sum $Z$ uses distances below $t-C$ and the late sum $Y$ distances above $t+C$. Then $|Y|\le Jx^{t+C}+x^t/100<x^t/50$. Either $Z=0$ or its integer norm and $|Z'|\le J\varphi^{t-C}$ give $|Z|>100x^t$. But in the first case $|T_0(f)-\eta x^t|$ lies between $x^t/4$ and $4x^t$, and in the second it lies between $x^t-4x^{2t}$ and $x^t+4x^{2t}$. Neither is possible. Thus $B$ is empty. Extending the finitely many chains backwards to their odd bases changes only finitely many indices. Lemma~\ref{trace} proves the converse. \qed

\clearpage
\section*{Formal Verification}

We formalised an independent proof of Erd\H{o}s Problem 267 and its extension to bounded dyadic counts in Lean 4.29.0 with Mathlib. The formalisation also proves Theorem~\ref{perturbation}. After simultaneous multiplicative perturbations of every selected index, it establishes the new dyadic bound and proves that the sum over the distinct resulting indices converges to an irrational number.

The source imports only Mathlib and uses no previous formal solution of Erd\H{o}s Problem 267. It compiled without errors or warnings. The audit of all 153 declarations found no proof placeholders or axioms beyond Lean's standard axioms. The accompanying archive includes the source, verification log and instructions for reproducing the check.

The sieve arguments, reciprocal-mass estimates, full field classification and multiplicity bounds lie outside the scope of this formal verification.

\section*{Comparison with related work}

Star Fleet Math \cite{SF} solved the original problem of Erd\H{o}s and Graham \cite[p.~65]{EG} for a much narrower class of sequences. Its theorem requires \textit{every} selected position to exceed the previous one by at least a fixed positive percentage. Our theorem allows that percentage to shrink arbitrarily close to zero. We only limit how many positions fall in each interval $[y,2y)$. For example:

\begin{itemize}[leftmargin=1.5em,itemsep=5pt]
\item \textbf{Consecutive positions are allowed.} We can choose pairs, triples or blocks of any fixed length around successive powers of two. We can keep different positions in each block, as long as infinitely many remain.
\item \textbf{Several sequences can be combined.} We can merge any finite number of sequences satisfying the ratio-gap condition, even when they overlap or form consecutive pairs. Proving irrationality for each sequence separately would leave this question open, since two irrational sums can add up to a rational number.
\item \textbf{Every position can move at once.} We can move each position up or down by any fixed factor, even if the order changes or several positions coincide. Theorem~\ref{perturbation} gives an explicit bound on how many distinct positions can then fall in each interval.
\end{itemize}

\begin{theorem}[Stability under simultaneous multiplicative perturbations]\label{perturbation}
Let $A\subseteq\N$ be infinite, with $|A\cap[y,2y)|\le D$ for every $y\ge1$. Fix $\lambda\ge1$ and let $b:A\to\N$ satisfy
\[
 a/\lambda\le b(a)\le\lambda a\qquad(a\in A).
\]
Then $B=b(A)$ is infinite and, for $k=\lceil\log_2(2\lambda^2)\rceil$,
\[
 |B\cap[y,2y)|\le Dk\qquad(y\ge1).
\]
If $m_1<m_2<\cdots$ enumerates $B$, then $\sum_{i\ge1}1/F_{m_i}$ converges to an irrational real. In particular the conclusion holds if the original indices satisfy the ratio-gap hypothesis of Erd\H{o}s Problem 267. The map $b$ need be neither increasing nor injective.
\end{theorem}
\begin{proof}
For each $u\in B\cap[y,2y)$ choose one $a$ with $b(a)=u$. Distinct outputs give distinct representatives, all lying in
$[y/\lambda,2\lambda y)\subseteq[y/\lambda,2^k y/\lambda)$.
The latter interval splits into $k$ dyadic intervals. An interval starting below one contributes at most one positive integer. Thus there are at most $Dk$ outputs. Each fibre over $u$ lies in $[u/\lambda,\lambda u]$ and is finite, so $B$ is infinite. Apply the dyadic irrationality theorem to its increasing enumeration. Indeed, if successive indices grow by a factor of at least $r>1$, then after $D=\lceil\log 2/\log r\rceil$ steps they have at least doubled.
\end{proof}

\clearpage
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}